\documentclass[11pt]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\else
  \usepackage{fontspec}
  \XeTeXlinebreaklocale "zh"
\fi
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\R}{\mathbb R}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{Common Recovery under Relabeling:\\Exact Cycle-Flow Duality and Rigid Stability Gaps}
\author{Chunqing Liu \and Chuyu Liu}
\date{December 30, 2026}
\begin{document}
\maketitle
\begin{abstract}
We study common recovery of the value at the origin from normalized subset-average observations in two abelian groups, with a single coefficient vector and directions related by an arbitrary labeling map. A parity-weighted bipartite graph gives an exact criterion for recoverability, including determination by an arbitrary nonlinear rule. In the finite model the optimal stability constant is a minimum over signed circulations measured in the original observation coordinates, and an attained dual maximum. The observation-coordinate norm is essential: in a five-direction binary example the exact common cost is \(7\), whereas the least independently charged closed-walk ratio is \(9\). We then construct, for each \(n\ge2\), two relabelings of the same \(6n+3\) directions in a single binary group. Both have recovery depth two, neither extends additively nor preserves a labeled triangle, and neither admits a reduction to fewer directions by mutually compatible additive maps. Their exact costs are \(10n+3\) and \((10n+3)/(2n-1)\). The ratio \(2n-1\) is sharp among the specified marked class with costs above five. Thus stability can separate without changing either underlying observation system, even under these rigidity constraints.
\end{abstract}


\section{Introduction}
The stability of a recovery procedure is not determined simply by its existence. This distinction becomes particularly sharp when the same numerical reconstruction rule must work in two observation systems. Even if observations come from the same set of directions in the same group, pairing them by different labels may change the best common coefficient norm dramatically.

Our earlier work~\cite{P1} treats a single binary observation system and proves that its odd girth identifies the first possible recovery depth, while even exact Cayley adjacency spectra need not determine optimal stability. Here we keep the two individual observation systems fixed and change only the matching of labels. The resulting obstruction is not visible in either marginal system.

The first issue is existence. The relevant multigraph has a left and a right copy of the group of possible endpoint sums. Each legal word gives one edge with gain equal to its length parity; the empty word is a calibration edge, not an available observation. Common recovery exists exactly when a closed walk has nonzero gain. In fact this also characterizes determination by an arbitrary, possibly nonlinear rule.

The second issue is stability. A word can be viewed either as an endpoint evaluation or as a normalized subset average. The triangular change of coordinates between them is invertible but does not preserve the \(\ell^1\)-norm. Optimal cost is therefore a norm of a \emph{net} signed circulation transformed back to observation coordinates, not the sum of independent edge fares. We give a finite example separating these values.

The main construction fixes a binary direction set with \(6n+3\) elements and couples its paired leaf labels in two ways. We reduce the full depth-two dual constraints to scalar inequalities on a directed graph. When the graph is two internally disjoint paths from a distinguished source to a distinguished sink of lengths \(\ell>m>0\), the exact price is
\[
 \frac{5(\ell+m)-2}{\ell-m}.
\]
The term \(-2\) is essential: the two paths share a starting observation, whose coefficients cancel. We use the formula to classify the marked class and attain an unbounded sharp ratio. We also show that neither extreme configuration can be compressed by mutually compatible additive maps and that the underlying direction set is indecomposable under labelwise additive splitting. These exclude simple explanations by independent redundant factors and evident label-preserving retractions.

Our use of linear duality, incidence graphs, subset inversion and relational cores is classical. The point is the exact form of the norm after the observation change of basis, its failure to reduce to independent edge fares, and the explicit rigid family with computable extremes.

\section{Observation model and common recovery}\label{sec:model}
Let \(G,H\) be abelian groups, written additively, \(D\subseteq G\), and \(u:D\to H\) any map. No additivity or injectivity is assumed. A word \(s=(a_1,\ldots,a_j)\) is legal at depth \(k\) if \(a_i\in D\) and \(0\le j\le k\); denote the legal words by \(W_k\) and nonempty ones by \(W_k^+\). Repetitions are allowed. Define the normalized reading of \(f:G\to\R\) by
\begin{equation}\label{eq:reading}
 A_s f=2^{-|s|}\sum_{J\subseteq[|s|]} f\left(\sum_{i\in J}a_i\right).
\end{equation}
Write \(u(s)=(u(a_1),\ldots,u(a_j))\), and define \(A_{u(s)}g\) similarly. Let \(A_\varnothing f=f(0)\) as notation only: the empty word is not available.
\begin{definition}
A common formula at depth \(k\) is a finitely supported family of real coefficients \(c_s\), \(s\in W_k^+\), satisfying
\begin{equation}\label{eq:common}
 \sum_s c_s A_s f=f(0),\qquad
 \sum_s c_s A_{u(s)}g=g(0)
\end{equation}
for all \(f:G\to\R\), \(g:H\to\R\). Its cost is \(\sum_s|c_s|\). The infimum is \(\kappa_k(D,u)\), with value \(+\infty\) when no formula exists.
\end{definition}
Allowing an indexed finite list with repeated words gives the same infimum, since grouping equal words never increases the absolute coefficient sum. For finite direction systems the infimum is attained when finite. The cost is the worst-case error for linear recovery when every reading may have independent error at most one.

Say that there is \emph{blind determination} when for all \(f,g\),
\begin{equation}\label{eq:blind}
 A_s f=A_{u(s)}g\quad(s\in W_k^+)
 \implies f(0)=g(0).
\end{equation}
This is precisely what is needed for a single possibly nonlinear rule on the union of the two attainable data sets to recover both targets. Indeed, the condition forces equal attainable data from different systems to have the same target. It also ensures that the target is well-defined on each individual data set: subtract two functions with equal data and compare with the other system's zero function.

For \(s\in W_k\) put \(\epsilon(s)=(-1)^{|s|}\), \(x(s)=\sum a_i\), \(y(s)=\sum u(a_i)\). For \(p:W_k\to\R\), define
\[
 (Tp)(s)=2^{-|s|}\sum_{J\subseteq[|s|]}p(s_J),
\]
where \(s_J\) is the ordered subword. Inclusion--exclusion on the Boolean lattice of positions gives
\begin{equation}\label{eq:inversion}
 (T^{-1}q)(s)=\sum_{J\subseteq[|s|]}
 (-1)^{|s|-|J|}2^{|J|}q(s_J).
\end{equation}
Repeated directions cause no exception: the inversion is on positions. In particular \(T\epsilon=\mathbf1_{\{\varnothing\}}\). For \(p_f(s)=f(x(s))\) and \(p_g(s)=g(y(s))\), \(Tp_f(s)=A_s f\) and \(Tp_g(s)=A_{u(s)}g\).

\section{The parity graph criterion}\label{sec:common}
Form the bipartite multigraph on \(G\sqcup H\) with one oriented edge from \(x(s)_L\) to \(y(s)_R\) for every \(s\in W_k\), carrying gain \(\epsilon(s)\). A backward traversal negates its gain. Parallel edges, including words with the same endpoints, are retained. The empty calibration edge joins the two origins with gain \(1\). All walks are finite and may repeat edges.

\begin{theorem}[Common recovery criterion]\label{thm:criterion}
For arbitrary abelian groups \(G,H\), subset \(D\), map \(u:D\to H\) and finite depth \(k\), the following are equivalent:
\begin{enumerate}
\item A common linear formula exists.
\item Blind determination holds.
\item The parity graph has a closed walk of nonzero gain.
\item There is no function \(V:G\sqcup H\to\R\) satisfying
 \(V(x(s)_L)-V(y(s)_R)=\epsilon(s)\) for all \(s\in W_k\).
\end{enumerate}
No finiteness assumption on the vertex set is needed.
\end{theorem}
\begin{proof}
A common formula implies blind determination. If all closed walks have gain zero, choose a root in each connected component and set \(V\) at each vertex equal to the gain of any walk from it to that root. Path independence follows by joining a walk to the reverse of another one. The edge equations follow. Conversely a potential telescopes to zero gain on every closed walk.

If such a potential exists, take \(f(x)=V(x_L)\), \(g(y)=V(y_R)\). Then \(p_f-p_g=\epsilon\). Applying \(T\) gives equal readings on every nonempty word, but \(f(0)-g(0)=1\). This violates blind determination.

Conversely, let a closed walk have nonzero gain \(\lambda\), and let \(w_s\in\mathbb Z\) be its signed multiplicities. Incidence balance gives \(\sum_s w_s f(x(s))=0\) and \(\sum_s w_s g(y(s))=0\) separately. On arbitrary \(q\) put
\[
 L(q)=\sum_s w_s(T^{-1}q)(s).
\]
It is a finitely supported linear functional. The coefficient of \(q(\varnothing)\) is \(\sum_s w_s\epsilon(s)=\lambda\), so \(L(q)=\lambda q(\varnothing)+\sum_{t\in W_k^+}d_tq(t)\). Apply this equality to \(q=Tp_f,Tp_g\), where the functional vanishes. Then \(c_t=-d_t/\lambda\) proves \eqref{eq:common}.
\end{proof}
The empty edge calibrates the graph but its reading never appears among the allowed formula's coefficients. At depth zero the graph contains only that edge and no closed walk of nonzero gain.

\section{The exact net-flow principle}\label{sec:dual}
Now assume \(G\) is finite; thus the legal word set \(W_k\) is finite. Only the finitely many actual group sums matter, so \(H\) need not be finite. Let \(\mathcal C\subseteq\R^{W_k}\) be the real signed circulation space for the parity graph, with zero net incidence at every vertex. Define
\[
 \lambda(w)=\sum_s w_s\epsilon(s),\qquad
 N(w)=\sum_{t\in W_k^+}|(wT^{-1})_t|.
\]
Here \(wT^{-1}\) denotes the row functional on the original normalized reading coordinates; the calibration coefficient is omitted. The dual constraints for \(f:G\to\R,g:H\to\R\) are
\begin{equation}\label{eq:dual}
 |A_s f+A_{u(s)}g|\le1\qquad(s\in W_k^+).
\end{equation}
Every feasible pair gives \(f(0)+g(0)\le\kappa_k(D,u)\) by multiplying the constraints by common formula coefficients and using the triangle inequality.

\begin{theorem}[Exact cycle-flow duality]\label{thm:net}
If \(G\) is finite and common recovery exists, then
\begin{equation}\label{eq:net}
 \kappa_k(D,u)=
 \min_{\substack{w\in\mathcal C\\\lambda(w)\ne0}}
   \frac{N(w)}{|\lambda(w)|}
 =\max_{\substack{f,g\\\text{\eqref{eq:dual}}}}(f(0)+g(0)).
\end{equation}
Both extrema are attained. The circulation space is generated over \(\R\) by signed multiplicity vectors of closed walks. Blind determination is equivalent to nonemptiness of the net-ratio set.
\end{theorem}
\begin{proof}
For a circulation with nonzero gain, the last part of Theorem~\ref{thm:criterion}'s proof works with real multiplicities, yielding \(c_t=-(wT^{-1})_t/\lambda(w)\). Its cost is the stated ratio.

Conversely let \(c\) be any common formula and define a row functional
\[
 w(p)=p(\varnothing)-\sum_{t\in W_k^+}c_t(Tp)(t).
\]
It annihilates both types of endpoint evaluation by \eqref{eq:common}, hence is a circulation. Its gain is one since \(T\epsilon=\mathbf1_{\{\varnothing\}}\), and \(wT^{-1}\) has coefficients \(1,-c_t\) on the empty and nonempty words. Its net ratio is exactly \(\|c\|_1\).

For attainment, let \(U\) be the direct sum of the finite-dimensional point-evaluation spaces on each set of endpoints; let \(R_s\in U\) be the vector of the two readings and \(e=(\delta_0,\delta_0)\). The common equations are \(\sum_s c_sR_s=e\). The affine feasible set intersected with a sufficiently large \(\ell^1\)-ball is compact. A minimizer exists and produces a minimizing circulation. The quotient norm on the span of the \(R_s\), defined by \(\inf\{\sum|c_s|:\sum c_sR_s=a\}\) for each \(a\) in that span, has a norming linear functional at \(e\) by Hahn--Banach. Extend it to \(U\); it is represented by a pair of real functions on the finite endpoint sets. Their values may be extended arbitrarily elsewhere. Norm at most one is exactly \eqref{eq:dual}, so weak duality gives equality and attainment.

Finally choose a spanning tree in each component of the finite multigraph on the incident vertices. Subtract the appropriate multiples of the fundamental closed walks for the nontree edges. The remaining circulation is supported on a forest and vanishes by leaf deletion. This also applies to finite-support circulations on an infinite graph.
\end{proof}
The formula involves net cancellation after inverse averaging. The positionwise absolute sum of nonempty coefficients of \(T^{-1}\) at an edge indexed by \(s\) is \(3^{|s|}-1\), before grouping coincident subwords. Charging this independently for every traversal and dividing total fare by absolute gain is a valid upper-bound construction, but not in general an exact representation of the optimal cost.

\subsection{An explicit obstruction to independent edge charging}\label{sec:small}
Let \(G=H=\F^3\), identifying \((i,j,k)\) with the integer \(4i+2j+k\). Write \(a,b,c,d,e\) for \(1,2,3,4,5\), and \(h=7\). Take \(D=\{a,b,c,d,e\}\), \(u_0=(c\,d)\), \(u_1=(a\,b)(c\,d)\) on \(D\).
\begin{lemma}[Depth-two baseline]\label{lem:five}
If \(0\notin D\), no common formula exists at depth one. Every common formula at depth two has cost at least \(5\). If the graph on \(D\) has a directed cycle of arcs \(x\to y\) with \(a+b=x,\ u(a)+u(b)=u(y)\), \(a,b\in D\), then \(\kappa_2(D,u)=5\).
\end{lemma}
\begin{proof}
The function \(f(0)=1\), \(f(x)=-1\) for \(x\ne0\) and \(g=0\) gives equal zero singleton readings with unequal targets. For the depth-two lower bound take \(f(0)=5\), \(f(x)=-3\) otherwise, \(g=0\). Single readings are \(1\); double readings are \(1\) or \(-1\) as the sum is zero or nonzero. This is dual feasible. For the upper bound an arc supplies the expression
\begin{equation}\label{eq:arc}
 A_a+A_b+A_x-2A_{a,b}.
\end{equation}
Direct expansion yields \(f(0)\) on the first system and \(g(0)+(g(u(x))-g(u(y)))/2\) on the second. Average over the directed cycle. The discrepancy telescopes and cost is at most \(5\).
\end{proof}

\begin{theorem}[Equality at cost five]\label{thm:five-iff}
Assume that \(G\) is finite, both groups have exponent two, \(0\notin D\), and \(u\) is injective on \(D\) with \(0\notin u(D)\). Then \(\kappa_2(D,u)=5\) if and only if the directed arc graph of Lemma~\ref{lem:five} contains a directed cycle. If, in addition, no three-term direction relation is preserved by \(u\), any common cost-five system has at least five different directions.
\end{theorem}
\begin{proof}
The cycle implication is Lemma~\ref{lem:five}. Conversely take a common formula of cost five, which exists by attainment. Applying it to the constant-one function shows \(\sum_s c_s=1\), so some coefficient is negative. Equality against the cost-five lower witness in Lemma~\ref{lem:five} implies that negative coefficients are supported on double words with nonzero sum, and every positive coefficient is on a singleton or a double word with sum zero. In the latter case the two directions are equal, by exponent two.

Let \(S\) be the nonempty set of sums of negatively weighted words; it does not contain zero. Put \(T=u(S\cap D)\), also not containing zero. Use auxiliary functions
\[
 F(x)=
 \begin{cases}1,&x\in S\cap D,\\2,&x\in S\setminus D,\\0,&x\notin S,\end{cases}
 \qquad B(y)=-\mathbf1_T(y).
\]
Their origin sum is zero, and \(F(a)+B(u(a))=0\) for every \(a\in D\), since \(u\) is injective there. The summed common equations give
\[
 \sum_s c_s\bigl(F(x(s))+B(y(s))\bigr)=0.
\]
Indeed the combined singleton reading vanishes; for a double its combined numerator consists of the endpoint term alone (the origin and direction terms vanish); multiply the combined common formula by four. Positive coefficients contribute zero: for singleton words this holds by the direction equality; for repeated directions both endpoint sums are zero. For a negative coefficient the bracket is nonnegative because \(x(s)\in S\). All summands are therefore nonpositive. They must individually vanish. Each negative word hence has its sum \(x\in S\cap D\) and image sum \(y(s)=u(z)\) for some \(z\in S\cap D\). The two letters of that word witness the arc \(x\to z\). Thus \(S\) is a finite nonempty subset of \(D\) in which every vertex has an outgoing arc within \(S\), so it contains a directed cycle.

For the size assertion, choose an arc \(x\to y\) on such a cycle witnessed by \(a,b\in D\). The four directions \(a,b,x,y\) are distinct: the nonzero and exponent-two assumptions give distinct \(a,b,x=a+b\); the target nonzero condition implies \(y\ne a,b\); and \(x\ne y\) because otherwise the relation \(a+b=x\) would be preserved by \(u\). The next arc on the cycle requires an expression of \(y\) as a sum of two directions. If no fifth direction existed, those summands could not equal \(y\) (the other would be zero) and would lie among \(a,b,x\), whose pairwise sums are again in \(\{0,a,b,x\}\). This is impossible. Thus at least five directions are required.
\end{proof}

\begin{proposition}\label{prop:small}
The two depth-two costs are \(5,7\) respectively. For \(u_1\), every closed walk of gain \(\lambda\) and independently charged fare \(F\) satisfies \(F\ge9|\lambda|\). Equality occurs at gain \(4\), fare \(36\).
\end{proposition}
\begin{proof}
For \(u_0\), the arcs \(b\to e\), \(e\to b\) are witnessed by pairs \((a,c)\), \((a,d)\). Apply Lemma~\ref{lem:five}. For \(u_1\), the coefficients \(+1\) on \((a),(b),(e),(c,d)\) and \(-1\) on \((a,b),(a,e),(b,e)\) give cost \(7\). To verify both common identities expand the averages using \(a+b=c,\ a+e=d,\ b+e=c+d=h\), and their images under the relabeling. All nonzero evaluations cancel and the coefficient at zero is one.

For a matching lower bound use \(L,R\) in Table~\ref{tab:cert}. Their target sum is \(7\); the singleton numerators are all \(2\). The double-reading numerators for \(a,b,c,d,e\) are
\[
 \begin{pmatrix}
 4&-4&-4&-4&-4\\-4&4&-4&-4&-4\\-4&-4&4&4&4\\-4&-4&4&4&4\\-4&-4&4&4&4
 \end{pmatrix}.
\]
Division by four verifies dual feasibility.
\begin{table}[htbp]\centering
\caption{Dual witnesses and independent-fare potentials for \(u_1\).}\label{tab:cert}
\begin{tabular}{c|rrrrrrrr}\toprule
\(x\)&0&\(a\)&\(b\)&\(c\)&\(d\)&\(e\)&6&\(h\)\\\midrule
\(L(x)\)&7&7&-1&3&-1&3&11&7\\
\(R(x)\)&0&-4&-12&-4&-8&-8&0&0\\
\(v_L(x)\)&0&-8&-24&-8&-16&-16&0&0\\
\(v_R(x)\)&-9&-17&-1&-9&-1&-9&-25&-17\\\bottomrule
\end{tabular}
\end{table}
For the fare use \(v_L,v_R\) from the same table. Direct substitution verifies
\[
 |v_L(x(s))-v_R(y(s))-9\epsilon(s)|\le3^{|s|}-1 .
\]
The empty residual is zero; each single residual is \(2\); double residuals have diagonal zero and off-diagonal entries \(-8\), except between distinct members of \(\{c,d,e\}\), where they are \(8\). Sum along the closed walk with signs reversed on backward traversals to obtain \(9|\lambda|\le F\). The alternating sequence of edges
\[
 (a,b),\ (d)^{-1},\ (a,e),\ (c,d)^{-1},\ (b,e),\ (c)^{-1}
\]
forms a closed walk starting at \(c_L\). Its gain is \(4\), fare \(8+2+8+8+8+2=36\).
\end{proof}
For the two relabelings, the only source triangles are the unordered triples \(\{a,b,c\}\) and \(\{a,d,e\}\); neither survives either permutation. Thus the cost-five example attains the preceding five-label lower bound under three-term incompatibility.

Thus the strict gap \(7<9\) already occurs without changing the two underlying direction systems. Independent edge charging cannot replace the optimization in Theorem~\ref{thm:net}.

\section{A binary marked family}\label{sec:construction}
Fix \(n\ge2\), put \(N=2n+1\), and let \(I=\{0,\ldots,2n\}\). In \(\F^I\) let \(v_x=\mathbf1+e_x\), where \(e_x\) is the coordinate vector. The \(N\) vectors \(v_x\) have exactly one nonempty square-free dependence: their full sum is zero. Indeed, if \(\sum_{x\in S}v_x=0\), then coordinatewise \(\mathbf1_S=(|S|\bmod2)\mathbf1\). Since \(N\) is odd, \(S\) is empty or all of \(I\). In particular there is no nonempty zero relation on at most four distinct vectors.

Take \(V=\F^I\times\F^I\). Define maps \(t,h:I\to I\) by enumerating the edges of two directed paths with common source \(0\) and sink \(n+1\):
\[
 (0,1,\ldots,n,n+1),\qquad
 (0,2n,2n-1,\ldots,n+1).
\]
The first path uses the edge indices \(0,\ldots,n\) in that order. The second uses \(2n,2n-1,\ldots,n+1\). Let \(t(i)\) and \(h(i)\) be the actual tail and head. The tail multiset contains the source twice, omits the sink, and contains each other vertex once. Let \(\sigma\) transpose \(0,n+1\), fixing all other vertices.

Our direction set is
\begin{equation}\label{eq:directions}
 C_x=(v_x,0),\qquad P_i^\eta=(\eta v_{t(i)},e_i)
 \quad(x,i\in I,\ \eta\in\F),\qquad
 D_n=\{C_x,P_i^\eta\}.
\end{equation}
All directions are distinct and nonzero, so \(|D_n|=3N=6n+3\). The basic relations are
\[
 P_i^0+P_i^1=C_{t(i)},\qquad C_{t(i)}+P_i^\eta=P_i^{1-\eta}.
\]
The tag coordinate shows these are the only three-distinct-direction zero-sum relations: two centers cannot sum to a direction; opposite petals with the same tag sum to a center; distinct tags cannot sum to a direction; and a center plus a petal is a direction precisely when the center is its tail.

Given a permutation \(\rho\) of \(I\), define a marked relabeling on \(D_n\) by
\begin{equation}\label{eq:marked}
 r_\rho(C_x)=C_{\sigma(x)},\qquad
 r_\rho(P_i^\eta)=P_{\rho(i)}^\eta .
\end{equation}
Put \(d(i)=\sigma(t(\rho(i)))\). Think of each edge \(i\) as a directed edge \(t(i)\to d(i)\). Its two petals add to \(C_{t(i)}\) in the source and to \(r_\rho(C_{d(i)})\) after relabeling. It therefore gives the arc formula \eqref{eq:arc}.

\begin{lemma}[Shape of the marked graph]\label{lem:graph}
The marked graph is the union of two simple paths from source \(0\) to sink \(n+1\), with disjoint interiors, and possibly disjoint directed cycles. If no cycle is present, the two positive path lengths satisfy \(\ell+m=N\).
\end{lemma}
\begin{proof}
The source has outdegree two, the sink outdegree zero, and all other vertices outdegree one. The indegree multiset is obtained by permuting the edges and applying \(\sigma\), which interchanges source and sink. Thus the source has indegree zero, the sink indegree two, and every other vertex indegree one. Follow each source edge. Because every internal vertex has exactly one entering and one outgoing edge, a path cannot repeat a vertex or meet the other path before reaching the sink. Every remaining vertex has one entering and one outgoing edge in the complement, so the complement is a disjoint union of cycles. If none remain, the paths use all \(N\) edges.
\end{proof}

A directed cycle forces cost \(5\) by Lemma~\ref{lem:five}. For the remaining case we reduce the entire depth-two optimization to a vertex inequality.

\section{Exact pricing by vertex strips}\label{sec:strips}
Assume that \(d(i)\ne t(i)\) for every edge, and write \(r=r_\rho\). For a proposed dual target \(K\), consider
\begin{equation}\label{eq:strip}
 |a_x|\le1,\qquad
 |K+h_{t(i)}-h_{d(i)}-a_{t(i)}|\le4
 \qquad(x,i\in I).
\end{equation}
\begin{lemma}[Exact dual reduction]\label{lem:strip}
There exist functions \(f,g:V\to\R\) satisfying the full depth-two dual constraints \eqref{eq:dual} and \(f(0)+g(0)=K\) if and only if \eqref{eq:strip} has a solution \(a,h\in\R^I\).
\end{lemma}
\begin{proof}
For directions \(x,y\), set \(s_x=f(x)+g(r(x))\) and \(s_{x,y}=f(x+y)+g(r(x)+r(y))\). Expanding the readings gives precisely
\[
 |K+s_x|\le2,\qquad |K+s_x+s_y+s_{x,y}|\le4\ (x\ne y).
\]
Repeated directions need no new inequality, because \(V\) has exponent two.

For necessity put \(a_x=(K+s_{C_x})/2,\ h_x=g(C_{\sigma(x)})/2\), and apply the double constraint to the two opposite petals of edge \(i\). With \(\alpha_\eta=(K+s_{P_i^\eta})/2\), the resulting inequality is
\[
 |2(\alpha_0+\alpha_1)-2(K+h_{t(i)}-h_{d(i)}-a_{t(i)})|\le4.
\]
The singleton inequalities bound \(|\alpha_0|,|\alpha_1|\le1\), giving \eqref{eq:strip}.

For sufficiency put
\[
 b_i=\bigl(K+h_{t(i)}-h_{d(i)}-a_{t(i)}\bigr)/4,\qquad |b_i|\le1.
\]
We prescribe \(f,g\) on every point relevant to a reading. First,
\[
\begin{array}{ll}
 f(0)=K,\quad g(0)=0,&
 f(C_x)=2a_x-K-2h_x,\quad g(C_{\sigma(x)})=2h_x,\\
 f(P_i^\eta)=2b_i-K,&g(P_{\rho(i)}^\eta)=0 .
\end{array}
\]
For distinct centers \(x\ne y\), set \(f(C_x+C_y)=K-2(a_x+a_y)\) and \(g(C_{\sigma(x)}+C_{\sigma(y)})=0\). For distinct petal tags \(i\ne j\), set \(f(P_i^\eta+P_j^\theta)=K-2(b_i+b_j)\) and \(g(P_{\rho(i)}^\eta+P_{\rho(j)}^\theta)=0\). For the mixed sums with \(x\ne t(i)\), assign \(f(C_x+P_i^\eta)=K-2(a_x+b_i)\). On target mixed sums put
\[
 g(C_{\sigma(x)}+P_{\rho(i)}^\eta)=
 \begin{cases}
 2K-2a_{t(i)}-4b_i,& x=t(i),\\
 0,&x\ne t(i).
 \end{cases}
\]

These prescriptions are consistent. A sum of two distinct centers determines the unordered pair, since otherwise there would be a nonempty relation on at most four distinct \(v_x\). A mixed sum has exactly one tag; its first coordinate is \(v_x+\eta v_{t(i)}\), determining \(x,\eta\) except for the two familiar petal identities \(x=t(i)\), which are excluded in the mixed source prescription. On the target side the same argument applies, and the exceptional prescription \(x=t(i)\) is not a target petal, since \(d(i)\ne t(i)\). A sum with two different tags determines the unordered pair of tags, which is all that its prescription uses. The tag counts separate these cases. Assign arbitrary values to all remaining points.

We have \(s_{C_x}=2a_x-K,\ s_{P_i^\eta}=2b_i-K\); hence singleton constraints hold. For doubles the expanded numerator vanishes for two distinct centers, two distinct tags, and mixed sums. This includes the source petal identity \(x=t(i)\), corrected by the corresponding nonzero target mixed value. For the pair of opposite petals of one tag the numerator is
\[
 4b_i-2(K+h_{t(i)}-h_{d(i)}-a_{t(i)})=-4b_i.
\]
Its absolute value is at most \(4\). This proves all double constraints and completes the extension.
\end{proof}

\begin{lemma}[Exact fork formula]\label{lem:fork}
If the marked graph consists of exactly two paths from its source to its sink, of positive lengths \(\ell>m\), then
\begin{equation}\label{eq:fork}
 \kappa_2(D_n,r_\rho)=\frac{5(\ell+m)-2}{\ell-m}.
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{eq:arc} along each path and sum. The first-system targets are \(\ell f(0)\) and \(mf(0)\), respectively. In the second system the corresponding multiples of \(g(0)\) have the same extra endpoint difference term. Subtract the two sums and divide by \(\ell-m\). Besides canceling that term, the singleton reading at the common source cancels, reducing the unnormalized cost from \(5(\ell+m)\) to at most \(5(\ell+m)-2\). Further coincidences can only reduce the cost. The formula gives feasibility and the upper bound.

For a matching dual certificate take \(K=(5(\ell+m)-2)/(\ell-m)\). Write \(p_0,\ldots,p_\ell\) and \(q_0,\ldots,q_m\) for the two paths. Set
\[
\begin{aligned}
 a_{p_i}&=1,& a_{q_j}&=-1\quad(0<j<m),\\
 h_{p_i}&=i(K-5),&
 h_{q_j}&=j(K+5)-2\quad(j>0),\qquad h_{q_0}=0.
\end{aligned}
\]
The endpoint assignments agree, since \(\ell(K-5)=m(K+5)-2\), and the interiors are disjoint. The strip expression is \(4\) on every long edge and \(-4\) on every short edge, including its first edge where \(a_{q_0}=1\). Thus \eqref{eq:strip} holds and Lemma~\ref{lem:strip} supplies a dual witness with value \(K\).
\end{proof}
In fact the upper bound on feasible dual values follows already by summing the strips along the paths, writing \(p,q\) for the common endpoints:
\[
 \ell(K-5)+1-a_p\le h_q-h_p
 \le m(K+5)-1-a_p.
\]
Subtract to eliminate the shared endpoint term, obtaining \((\ell-m)K\le5(\ell+m)-2\). The explicit certificate saturates the exact inequality.

\begin{theorem}[Marked cost classification]\label{thm:class}
Every marked relabeling \eqref{eq:marked} has common recovery depth two. If its graph contains a directed cycle, its depth-two cost is \(5\). Otherwise its path lengths satisfy \(\ell+m=2n+1,\ \ell>m\ge1\), and
\begin{equation}\label{eq:class}
 \kappa_2(D_n,r_\rho)=\frac{10n+3}{\ell-m}.
\end{equation}
\end{theorem}
\begin{proof}
A directed cycle, including a loop, is an arc cycle of Lemma~\ref{lem:five}. Otherwise Lemma~\ref{lem:graph} gives the two positive path lengths, unequal because their sum is odd. Apply Lemma~\ref{lem:fork}. Depth one is impossible by Lemma~\ref{lem:five} and all depths at least two permit the same common formula.
\end{proof}

\section{The sharp extreme pair}\label{sec:extremes}
Consider the two permutations
\[
 \rho_{\rm bal}(i)=
 \begin{cases}
 i+1,&0\le i<n,\\0,&i=n,\\2n,&i=n+1,\\i-1,&n+2\le i\le2n,
 \end{cases}\qquad
 \rho_{\rm long}(i)=
 \begin{cases}
 i+1,&0\le i<2n-1,\\0,&i=2n-1,\\2n,&i=2n .
 \end{cases}
\]
The first restores exactly the two original paths of lengths \(n+1,n\). In the second case the long path is \(0,1,\ldots,n,n+2,\ldots,2n,n+1\) of length \(2n\), and the other is the direct edge from \(0\) to \(n+1\). These follow from the definition of \(d(i)=\sigma(t(\rho(i)))\). For example, in the long case edges \(0,\ldots,n-1\) proceed consecutively; the next goes from \(n\) to \(n+2\); edges \(n+1,\ldots,2n-1\) continue along that listed path; edge \(2n\) joins source to sink.

\begin{theorem}[Sharp marked stability gap]\label{thm:sharp}
Let \(\mathcal P_n\) be the set of exact depth-two costs strictly greater than \(5\) over the marked relabelings. Then
\[
 \min\mathcal P_n=\frac{10n+3}{2n-1},\qquad
 \max\mathcal P_n=10n+3,\qquad
 \max_{p,q\in\mathcal P_n}\frac pq=2n-1.
\]
The low and high extremes are attained by \(r_{\rho_{\rm long}}\) and \(r_{\rho_{\rm bal}}\) respectively. Both individual direction systems have single-system depth-two cost \(5\). In particular for any real \(M\) and integer \(B\), one may choose \(n>B\) with the ratio of these common costs exceeding \(M\).
\end{theorem}
\begin{proof}
By \eqref{eq:class}, each positive difference \(\ell-m\) is between \(1\) and \(2n-1\). This gives the two bounds; the displayed permutations attain them. The minimum is genuinely above \(5\) since \(10n+3>5(2n-1)\). Their ratio gives the claimed sharp maximum. For the single-system cost, apply Lemma~\ref{lem:five} to the identity labeling: every petal pair provides a loop on its tail and hence cost \(5\). The unbounded statement follows by choosing \(n\) large.
\end{proof}
The qualification strictly greater than five is important. The result is sharp in the stated marked class with that qualification, not a claim about arbitrary permutations, arbitrary finite systems, or a ratio obtained by including every cost-five case.

\section{Rigidity of the extreme configurations}\label{sec:rigidity}
\begin{definition}
For a direction system \((D,u)\) distinguish the two ternary relations on its labels
\[
 R_L(x,y,z): x+y=z,\qquad R_R(x,y,z):u(x)+u(y)=u(z).
\]
A two-relation endomorphism is a self-map of \(D\) preserving both relations. A \emph{labelwise splitting map} is an additive map \(p:V\to V\) with \(p(x)\in\{0,x\}\) for every \(x\in D\). A compatible morphism from \((G,D,u,H)\) to \((G',D',u',H')\) is a pair of group homomorphisms \(\alpha:G\to G'\), \(\beta:H\to H'\) with \(\alpha(D)\subseteq D'\) and \(u'(\alpha(x))=\beta(u(x))\) for every \(x\in D\).
\end{definition}
Compatible morphisms transfer every common formula to the target system with the same coefficients, by pulling back arbitrary functions through the homomorphisms. Thus morphisms in both directions give equality of cost infima at every depth. The converse is not asserted.

\begin{lemma}[No labelwise splitting]\label{lem:connected}
Any labelwise splitting map on \(D_n\) kills all directions or fixes all directions.
\end{lemma}
\begin{proof}
Let \(S=\{x:p(C_x)=C_x\}\). Applying \(p\) to \(\sum_x C_x=0\) yields \(\sum_{x\in S}C_x=0\). The unique square-free relation on the centers gives \(S=\varnothing\) or \(S=I\). Applying \(p\) to \(P_i^0+P_i^1=C_{t(i)}\) then forces both petals to be killed in the first case or both fixed in the second. Indeed distinct nonzero petals cannot sum to zero, and a lone petal cannot equal a center.
\end{proof}
In particular a direct product splitting in which every direction lies wholly in one factor cannot have both factors carrying nonzero directions. The underlying vector space of course has abstract direct product decompositions; the assertion concerns the labeled system.

\begin{lemma}[Three-term incompatibility]\label{lem:triangles}
For either extreme relabeling \(r\), if \(x,y,x+y\in D_n\), then \(r(x+y)\ne r(x)+r(y)\). In particular no additive map \(V\to V\) restricts to \(r\) on \(D_n\).
\end{lemma}
\begin{proof}
Every edge of either extreme graph has distinct tail and head. The only possible source relation pairs are opposite petals of one tag or a center with a petal of that tail. For opposite petals the target sum is \(C_{\sigma(d(i))}\) and the relabeling of their source sum is \(C_{\sigma(t(i))}\), which is different. For a mixed relation to remain a relation after relabeling, the image center must be the tail center of the target tag, requiring \(d(i)=t(i)\). No additive extension is possible, because it would preserve even a single petal-pair relation.
\end{proof}

\begin{lemma}[Rigidity of the two relation lists]\label{lem:endomorphism}
For either extreme relabeling, every two-relation endomorphism \(F:D_n\to D_n\) fixes each center and maps each two-element petal pair onto itself, possibly interchanging its members. In particular \(F^2\) is the identity on \(D_n\).
\end{lemma}
\begin{proof}
For every edge \(i\), the two equations
\[
 R_L(P_i^0,P_i^1,C_{t(i)}),\qquad
 R_R(P_i^0,P_i^1,C_{d(i)})
\]
hold. Their images imply that the two image petals sum to a direction in the source and after relabeling also sum to a direction in the target. They cannot coincide since zero is not a direction. The pair cannot be two centers or different tags, or a mixed center-petal pair (which cannot be a relation pair in both systems when \(d(i)\ne t(i)\)). Thus the images are opposite petals of some edge \(j\). The first relation forces \(F(C_{t(i)})=C_{t(j)}\); the second, using the bijectivity of \(r\) on directions, forces \(F(C_{d(i)})=C_{d(j)}\). Every center is incident to some edge. Consequently the image defines a directed graph endomorphism on vertices and edges.

For the balanced extreme the graph is the union of the two source-to-sink paths of distinct lengths \(n+1,n\). The path of length \(n+1\) is the unique directed walk of that length in the entire graph, so its image is itself, edge by edge. The endpoints are fixed, and the unique walk of length \(n\) between them is then fixed as well. For the other extreme, the same argument fixes the unique longest walk of length \(2n\), then the direct edge between its endpoints. Thus the image edge \(j\) equals \(i\) in each case. Every center is fixed, and the two petals on each edge are mapped to opposite petals on that edge, proving the claim.
\end{proof}

\begin{theorem}[No two-way compression]\label{thm:core}
For either extreme relabeling, a finite direction system admitting compatible morphisms both from and to \((D_n,r)\) has at least \(6n+3\) directions. More precisely the outgoing source map is injective on \(D_n\). A compatible retraction with a section on the target directions induces a bijection of direction sets.
\end{theorem}
\begin{proof}
Compose the two morphisms. Additivity of the source maps preserves \(R_L\), and additivity of the target maps together with the commuting identities preserves \(R_R\). Lemma~\ref{lem:endomorphism} makes this composite injective on the original labels. Hence its first factor is injective there, proving the size bound. A section on the target directions also makes the outgoing map surjective, giving the last assertion.
\end{proof}
Theorem~\ref{thm:sharp} and the preceding rigidity statements give the promised separation: the two systems have literally the same group and direction set in both marginals, and hence identical individual adjacency spectra, without relying on a nontrivial cospectrality construction. Their single and common recovery depths are all two. Nevertheless their common stability ratio is unbounded, even with the specified rigidity requirements.

\section{Relation to existing methods and limitations}\label{sec:discussion}
The character formulation of subset averages is related to polynomial representations in the query model of Beals et al.~\cite{Beals} and the nondeterministic-degree framework of de Wolf~\cite{deWolf}; dual polynomials~\cite{Sherstov} and finite optimal recovery~\cite{EttehadFoucart} give general context for dual witnesses. We use classical finite-dimensional duality and elementary subset inversion. Those methods do not alone give the explicit marked-class prices.

Classical cycle-mean and minimum cost-to-time-ratio algorithms~\cite{Karp,Bringmann} optimize additive edge weights. Here gains are signed and the cost lives in the transformed observation norm. Proposition~\ref{prop:small} excludes the particular independent edge-fare reduction, but does not exclude all more elaborate graph or lifted optimization representations. Likewise the core argument is grounded in standard relational cores~\cite{Bodirsky} and cubelike graph cores~\cite{Cubelike}; our compatible morphisms preserve two labeled additive-relation lists through two group maps. They do not coincide with arbitrary homomorphisms of a single Cayley graph.

The sharp ratio is for the specified marked class above cost five, not the unrestricted relabeling or all finite systems. A smaller canonical combinatorial description of the net-flow norm, valid at arbitrary depth, remains an interesting problem. Nor do the finite constructions here establish their realization in arbitrary arithmetic or analytic models.

\section*{Acknowledgments}
The authors thank the developers of the Gaussian localization and norms research project and OpenAI's mathematics research environment for motivating the finite observation questions considered here.
The authors used ChatGPT to assist with this research.

\end{document}